\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.8in,bottom=0.65in,footskip=0.3in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Uniqueness and ties for the cyclic shift in Permutation Wordle},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Uniqueness and ties for the cyclic shift\\in Permutation Wordle}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
In Permutation Wordle a strategy reorders the wrong entries of a guess by a prescribed permutation $s_k$ of their $k$ positions. A.~Hiveley conjectured that among strategies with all $s_k$ derangements, the cyclic shift strictly maximizes the number of secrets found at exactly the third guess. As stated this fails, because the opposite cyclic shift ties. We prove that it is the only tie: for $n\ge4$ the maximum is attained exactly by the two cyclic shifts. In contrast, if more guesses are allowed, many strategies attain the maximum: every cyclic strategy that departs from the cyclic shift only on wrong sets of bounded size $K$ solves exactly the same secrets within $r$ guesses, provided $K(n-r+(K-1)(K-2)/2)<n$. Both results are formally verified in Lean~4.
\end{abstract}

\section{Statement}
A \emph{strategy} of length $n$ is a sequence $S=(s_1,\dots,s_n)$ with $s_k$ a permutation of $\{1,\dots,k\}$; it is \emph{deranged} if $s_k$ has no fixed point for $2\le k\le n$~\cite{h}; the game and the cyclic shift below are due to Kutin and Smithline~\cite{ks}. To find a secret $\pi\in\mathfrak S_n$, the first guess is the identity. If the wrong positions of the current guess are $i_1<\dots<i_k$, the next guess keeps all other entries and moves the entry at position $i_j$ to position $i_{s_k(j)}$. Let $c_3(S)$ be the number of secrets found exactly at the third guess, that is, the coefficient of $x^3$ in the generating function $f_S$. The \emph{cyclic shift} $C$ has $s_k\colon j\mapsto j+1 \pmod k$ and its mirror $L$ has $s_k\colon j\mapsto j-1\pmod k$.

Hiveley~\cite[Conjecture~6]{h} (Conjecture~4.2 in the arXiv version) asks whether $c_3(C)>c_3(S)$ for all deranged $S$; it is to be read with $S\ne C$ and $n\ge4$. Since $c_3(L)=c_3(C)$ by the symmetry $i\mapsto n+1-i$, it is false as stated; this was observed and formally proved in~\cite{fp}, where the corrected form with $S\ne C,L$ is stated without proof.

\begin{theorem}\label{t1}
Let $n\ge4$ and let $S$ be a deranged strategy of length $n$. Then $c_3(S)\le c_3(C)$, with equality if and only if $S=C$ or $S=L$.
\end{theorem}

The inequality is not new: by~\cite[Theorem~\ref{t1}0]{ksv} no deterministic strategy solves more than $1+A(n,1)+A(n,2)$ secrets within three guesses, where $A(n,k)$ are the Eulerian numbers, and the shorter games are the same for all deranged strategies. Uniqueness was proved in~\cite[Theorem~7]{h} for the strategies that agree with $C$ except in $s_n$, with $s_n$ an $n$-cycle (formal proofs are in~\cite{fp,atlas}). The equality case for all deranged strategies is what is added here; the proof below also reproves the inequality.

\section{Proof}
For $I\subseteq\{1,\dots,n\}$ with elements $i_1<\dots<i_k$ let $\rho_I$ be the permutation that fixes everything outside $I$ and sends $i_j$ to $i_{s_k^{-1}(j)}$. With guesses regarded as permutations, a guess $g$ with wrong set $I$ is followed by $g\rho_I$. Let $I$ be the set of non-fixed points of $\pi$. The second guess is $\rho_I$; if $J\subseteq I$ is its wrong set, the third guess is $\rho_I\rho_J$. Hence $c_3(S)=\sum_I |G(I)|$, where $G(I)$ consists of the $J\subseteq I$ with $|J|\ge2$ such that $\rho_I\rho_J$ has no fixed point in $I$; indeed $J$ is recovered from $\pi=\rho_I\rho_J$ as the set where $\pi$ and $\rho_I$ differ. Let $m=|I|$ and, for $m\ge2$, $\sigma=\rho_I^{-1}$, a fixed-point-free permutation of $I$. The complement of $G(I)$ among the subsets of size at least $2$ is
\[ B(I)=\{J\subseteq I: |J|\ge2,\ \rho_Jx=\sigma x\text{ for some }x\in J\}.\]
So $|G(I)|=2^m-m-1-|B(I)|$.

If $m\le1$ then $G(I)$ is empty, and if $m=2$ then $J=I$ lies in $B(I)$, so $G(I)$ is empty again. Let $m\ge3$.

\begin{lemma}\label{l1}
For $S=C$ we have $|B(I)|\le m$.
\end{lemma}
\begin{proof}
Here $\rho_J x$ is the cyclic predecessor of $x$ in $J$ and $\sigma x$ is the cyclic successor of $x$ in $I$, in the increasing order. Let $J\in B(I)$ with $\rho_Jx=\sigma x=y$. No element of $J$ lies strictly between $y$ and $x$ (going cyclically upwards), and no element of $I$ lies strictly between $x$ and $y$. Hence $J=\{x,y\}$. So $B(I)\subseteq\{\{x,\sigma x\}:x\in I\}$.
\end{proof}

\begin{lemma}\label{l2}
For every deranged $S$ we have $|B(I)|\ge m$. If $m\ge4$ and $|B(I)|=m$, then $\sigma$ has no $2$-cycle, and no set $\{x,\sigma x,z\}$ with three elements lies in $B(I)$.
\end{lemma}
\begin{proof}
Each $\{x,\sigma x\}$ is in $B(I)$, since $\rho_J$ swaps the two elements of a set $J$ of size $2$. Suppose $\sigma^2x=x$ and $z\in I\setminus\{x,\sigma x\}$, and put $J=\{x,\sigma x,z\}$. Then $\rho_J$ is a $3$-cycle on $J$, so $\rho_Jx=\sigma x$ or $\rho_J(\sigma x)=x=\sigma(\sigma x)$; thus $J\in B(I)$. Now assign to each $x\in I$ the set $\{x,\sigma x\}$, except that for the larger element $x$ of each $2$-cycle we assign $\{x,\sigma x,z_x\}$ with a chosen $z_x$. These $m$ sets are distinct and lie in $B(I)$. If $m\ge4$ and $\sigma$ has a $2$-cycle, there are at least two choices of $z$ for it, which gives one more member of $B(I)$. If $\sigma$ has no $2$-cycle, the $m$ assigned sets all have size $2$, so a member of size $3$ would again give $|B(I)|>m$.
\end{proof}

\begin{proof}[Proof of Theorem 1]
By Lemmas~\ref{l1} and~\ref{l2}, $|G_S(I)|\le|G_C(I)|$ for every $I$, which gives the inequality. Suppose $c_3(S)=c_3(C)$. Then $|G_S(I)|=|G_C(I)|$, hence $|B_S(I)|\le m$, for every $I$ with $m\ge4$, and Lemma~\ref{l2} applies. Take $x\in I$, $y=\sigma x$, any $z\in I\setminus\{x,y\}$ and $J=\{x,y,z\}$. Since $J\notin B(I)$ and $\rho_J$ is a $3$-cycle, $\rho_Jx=z$. Now $s_3$ is one of the two cyclic shifts.

If $s_3$ is the shift $j\mapsto j+1$, then $\rho_J$ is the cyclic predecessor in $J$. So, going downwards from $x$, one meets $z$ before $y$: $z$ lies cyclically between $y$ and $x$. As this holds for all $z$, no element of $I$ lies between $x$ and $y$, that is, $y$ is the cyclic successor of $x$ in $I$. Hence $\rho_I=\sigma^{-1}$ is the cyclic predecessor in $I$, and $s_m$ is $j\mapsto j+1$. If $s_3$ is $j\mapsto j-1$, the same argument with the order reversed shows that $s_m$ is $j\mapsto j-1$.

Every $m\in\{4,\dots,n\}$ occurs, and $s_1,s_2$ are forced. Therefore $S=C$ or $S=L$. The converse is the symmetry mentioned above.
\end{proof}

\section{Ties for more guesses}
By~\cite[Theorems~7 and~10]{ksv}, $C$ solves the largest possible number $\sum_{0\le k<r}A(n,k)$ of secrets within $r$ guesses for every $r$. Theorem~\ref{t1} might suggest that $C$ and $L$ are the only deranged strategies doing so for $3\le r\le n-1$; an exhaustive computer search confirms this for $n=4,5$. It is false in general. Call $S$ \emph{cyclic} if $s_k$ is a $k$-cycle for $2\le k\le n$.

\begin{theorem}\label{t2}
Let $S$ be a cyclic strategy of length $n$ with $s_k$ equal to the cyclic shift for all $k>K$, let $r\le n$, and suppose
\[K\Bigl(n-r+\tfrac{(K-1)(K-2)}{2}\Bigr)<n.\]
Then $S$ and $C$ solve exactly the same secrets within $r$ guesses. In particular $S$ attains the maximum.
\end{theorem}

For $K=3$ and $s_3$ reversed this gives a third optimal strategy for $r=n-1$ and every $n\ge7$. Since there are $\prod_{k=3}^{K}(k-1)!$ choices of $(s_3,\dots,s_K)$, the number of optimal deranged strategies for $r=n-1$ is unbounded as $n\to\infty$.

\begin{proof}
Fix a secret. For a guess $g$ let $W$ be its set of wrong positions, and for $x\in W$ let $\delta(x)\in\{1,\dots,n-1\}$ be the number of steps from $x$ cyclically upwards to the position where the entry $g(x)$ belongs; that position is again in $W$.

(a) \emph{Under $C$, if $x$ is wrong in guess $t+1$ then $\delta(x)\le n-1-t$.} This is clear for $t=0$. For $t\ge1$, a position wrong in guess $t+1$ was already wrong in guess $t$, so $x\in W$. Let $y$ be the cyclic predecessor of $x$ in $W$, where $W$ now is the wrong set of guess $t$. The next guess has at $x$ the entry that was at $y$. Its destination lies in $W$, differs from $y$, and differs from $x$ as $x$ is still wrong. No element of $W$ lies strictly between $y$ and $x$, so going upwards from $y$ one passes $x$ before the destination. Hence the new $\delta(x)$ is smaller than the old $\delta(y)$.

(b) \emph{If $W\ne\emptyset$ then $\sum_{x\in W}\delta(x)\ge n$.} The map taking $x$ to the destination of $g(x)$ permutes $W$, so the sum is divisible by $n$, and it is positive.

(c) \emph{Under any cyclic strategy, if a guess has $k$ wrong positions then the secret is guessed at most $b(k)$ rounds later, where $b(0)=0$ and $b(k)=1+(k-1)(k-2)/2$.} Use induction on $k\ge2$. While the wrong set stays equal to $W$, the same $k$-cycle is applied to it, so every wrong entry visits every position of $W$ in turn; hence the wrong set first shrinks after some $j\le k-1$ rounds. If it becomes empty we are done, as $j\le b(k)$. Otherwise take a position $q$ still wrong after $j$ rounds. The entry belonging at $q$ arrives there after $e\le k-1$ rounds of the same cycle, and $q$ would then leave the wrong set, so $j<e$ and $j\le k-2$. By induction at most $b(k-1)$ further rounds are needed, and $k-2+b(k-1)=b(k)$.

Now $S$ and $C$ make the same guesses as long as the wrong sets have more than $K$ elements. Suppose one of them solves the secret within $r$ guesses. Then among the first $r$ guesses there is one with at most $K$ wrong positions; let guess $t+1$, $t\le r-1$, be the first, with $k$ wrong positions. It is common to $S$ and $C$. By (c) each of them finishes by guess $t+1+b(k)$. If this exceeded $r$, then $k\ge2$ and $t\ge r-b(k)\ge r-b(K)$, so by (a) every wrong position would have $\delta(x)\le n-r+(K-1)(K-2)/2$. The sum of the $\delta(x)$ would then be less than $n$, contradicting (b). So both solve it within $r$ guesses.
\end{proof}

\section{Formal verification}
\raggedright
Theorem~\ref{t2} is \path{solved_iff_cyclicShift} (with \path{card_solved_eq_cyclicShift} for the numbers and \path{reverseThree_tie} for the example). Theorem~\ref{t1} is verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 as \path{coeff_three_eq_iff} and \path{coeff_three_le_cyclicShift}; \path{bestCubicConjectureUpToReversal_holds} proves the proposition stated in~\cite{fp}, whose definitions are used unchanged. The code is in the folder \path{permutation-wordle} of
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{87b8bf96cddd140c6514a568ddb8496ad4ee55ab}
\end{center}
The only axioms used are \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}